\documentclass[11pt]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Sharp finite-tag certificates of Euclidean spectral nonpositivity},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}

\title{Sharp finite-tag certificates of Euclidean spectral nonpositivity}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study a scalar Euclidean spectral-positivity test with an unknown positive common gain and arbitrary polynomial contact term of degree at most $k$. The tree-level difference of a massless and a massive pole is distinguishable from every nonzero finite positive Stieltjes measure at any $k+3$ distinct positive tags, and this number is sharp even with deterministic adaptive exact queries. We obtain the exact max-norm distance to the null class by a weighted divided difference, with an attained nearest null and the sharp adversarial-noise threshold. For finite signed measures of zero mass and nonzero finite first moment, a high-tag rational-query protocol terminates on each fixed alternative without a known spectral scale. These are scalar representation tests, not assertions about Lorentzian unitarity or causality.
\end{abstract}

\section{Observation model}
Positive spectral representations can impose restrictions on Euclidean response functions. A negative residue in a stipulated bare coefficient, however, is not itself a decision about interacting physical unitarity or a Lorentzian continuation prescription \cite{quadratic,ghost,fakeon}. The question considered here is a finite-information one: how many scalar observations certify failure of the positive representation when ordinary polynomial calibration ambiguity is unrestricted?

Fix $k\in\mathbb Z_{\ge0}$. Observe
\[
 y(t)=gF(t)+P(t),\qquad t>0,\quad g>0,\quad P\in\mathbb R[t],\quad \deg P\le k .
\]
The null class consists of $F_\mu(t)=\int_{[0,\infty)}(t+x)^{-1}\,d\mu(x)$,
where $\mu$ is an arbitrary nonzero finite positive measure. Mass at zero is explicitly allowed. The positive gain can be absorbed in $\mu$. The tree alternative is the scalar coefficient
\[
 F_m(t)=\frac1t-\frac1{t+m},\qquad m>0 .
\]
It is motivated by the Euclidean bare spin-two two-pole difference in \cite{quadratic}; we stipulate one scalar conserved-source channel and take the two functions above as the entire mathematical model. We do not reconstruct a full tensor response. The polynomial is independent of the gain and measure and is not bounded. For deterministic noise, the observation at each tag differs from its true value by at most $\delta$ in absolute value.

\section{The exact finite-information null cone}
Set $r=k+1$ and consider $r+2=k+3$ distinct tags ordered $0<t_0<\cdots<t_{r+1}$. Put $q_0=t_0/t_{r+1}$. Define two linear functionals on the data vector $y$:
\[
 A=ay=(-1)^r[t_0,\ldots,t_r]y,\qquad
 B=by=(-1)^r[t_1,\ldots,t_{r+1}]y,
\]
where brackets denote divided differences with their usual recursive convention. Both annihilate every contact polynomial of degree at most $r-1=k$. For $x\ge0$ write
\[
 u(x)=\prod_{i=0}^{r}(t_i+x)^{-1},\qquad
 v(x)=\prod_{i=1}^{r+1}(t_i+x)^{-1}.
\]
The signed order-$r$ divided difference of $(t+x)^{-1}$ on the first (respectively second) menu is $u(x)$ (respectively $v(x)$). Indeed the identity holds for order zero; subtracting the two neighboring products in the recursive divided difference yields the factor minus the last-minus-first gap with the common denominator, proving the next order.

For any null, after gain absorption,
\[
 A=\int u\,d\mu>0,\qquad
 \frac BA=\frac{\int q(x)u(x)\,d\mu(x)}{\int u(x)\,d\mu(x)},
 \quad
 q(x)=\frac{v(x)}{u(x)}=\frac{t_0+x}{t_{r+1}+x}.
\]
Since $q$ increases strictly from $q_0$ to the unattained value $1$,
\begin{equation}\label{cone}
 A>0,\qquad q_0 A\le B<A .
\end{equation}
Conversely each such pair is realized by the positive atom of mass $A/u(x)$ at
\[
 x=\frac{(B/A)t_{r+1}-t_0}{1-B/A}\ge0 .
\]
The two rows $a,b$ are independent because their respective nonoverlapping endpoints have nonzero coefficients. Their common kernel has dimension $r$, which equals the dimension of sampled polynomials of degree at most $r-1$. Since such polynomials lie in the kernel, they exhaust it. After selecting the atom, any remaining sample discrepancy is therefore realized exactly by an admissible polynomial. Thus \eqref{cone} characterizes the actual null data, including its attained massless lower boundary but not its unachievable upper boundary.

For the tree, $A=g(u(0)-u(m))>0$ and $B=g(v(0)-v(m))>0$, and
\begin{equation}\label{hviol}
 B-q_0 A=-g\,u(m)(q(m)-q_0)<0 .
\end{equation}
This is a strict violation for every $m,g>0$ and every distinct positive tag menu. No high-tag approximation has entered.

\section{Exact certificate and attained noise distance}
Define the full-menu signed order-$(r+1)$ divided-difference coefficients
\[
 C_i=\frac{(-1)^{r+1}}{\prod_{j\ne i}(t_i-t_j)},\qquad
 \mathcal L(y)=\sum_{i=0}^{r+1}t_i C_i y_i .
\]
By the explicit divided-difference formula, $\mathcal L$ is the signed order-$(r+1)$ difference of $ty(t)$. The coefficient relations, with the shorter rows extended by zero, are
\[
 a_i=-(t_i-t_{r+1})C_i,\qquad b_i=-(t_i-t_0)C_i.
\]
Hence $h=b-q_0 a=-(1-q_0)(t_i C_i)_i$. Also $\mathcal L(P)=0$ since $tP$ has degree at most $r$. Directly using $t/(t+x)=1-x/(t+x)$ and the resolvent identity gives
\begin{equation}\label{direct}
 \mathcal L(y_{\rm null})=-\int\frac{x\,d\mu(x)}{\prod_i(t_i+x)}\le0,
 \qquad
 \mathcal L(y_{\rm tree})=\frac{gm}{\prod_i(t_i+m)}>0 .
\end{equation}
The latter follows since $tF_m=m/(t+m)$. This is the same certificate as \eqref{hviol}, in a single weighted divided difference.

\begin{theorem}\label{threshold}
For any tree data vector $y$ and the entire null data set $\mathcal N$ at $k+3$ distinct positive tags, the exact maximum-norm distance is
\begin{equation}\label{dist}
 d=\operatorname{dist}_\infty(y,\mathcal N)
 =\frac{q_0 A-B}{\|b-q_0a\|_1}
 =\frac{gm}{\left(\prod_i(t_i+m)\right)\left(\sum_i t_i|C_i|\right)}.
\end{equation}
The minimum is attained by a positive massless atom plus a polynomial of degree at most $k$. The necessary and sufficient pointwise threshold for distinguishing this tree record from the entire positive null, uniformly over the two models' adversarial errors bounded by $\delta$, is $d>2\delta$.
\end{theorem}
\begin{proof}
Put $D=q_0 A-B>0$, $h=b-q_0a$. Every null $z$ satisfies $hz\ge0$ and $hy=-D$, so H\"older's inequality gives $\|z-y\|_\infty\ge D/\|h\|_1$. To prove attainment, the signs of the two coefficient rows matter. On the first row's support, $\operatorname{sgn}a_i=(-1)^i$; on the second's support, $\operatorname{sgn}b_i=(-1)^{i-1}$. Thus they oppose on their overlap. In particular $\|h\|_1=\|b\|_1+q_0\|a\|_1$. Set $d=D/\|h\|_1$ and $e_i=d\operatorname{sgn}h_i$. Then
\[
 A'=a(y+e)=A-d\|a\|_1,\qquad
 B'=b(y+e)=B+d\|b\|_1=q_0 A',
\]
and crucially
\[
 A'=\frac{A\|b\|_1+B\|a\|_1}{\|b\|_1+q_0\|a\|_1}>0 .
\]
The positivity follows from $A,B>0$ for the tree. Hence $y+e$ is an actual member of \eqref{cone}, represented by the mass $A'/u(0)$ at zero and a contact polynomial. This proves the attained distance; \eqref{direct} and the row relation give the last expression in \eqref{dist}.

Given noisy $y_{\mathrm{obs}}$, the certificate
\[
 \mathcal L(y_{\rm obs})-\delta \sum_i t_i|C_i|>0
\]
rejects the positive null soundly. It succeeds for every allowed corruption of a fixed tree precisely when $d>2\delta$. If $d\le2\delta$, take the midpoint of the tree and the attained nearest null. It is within distance $\delta$ of both, so no deterministic classification can be guaranteed. This includes equality.
\end{proof}

For $k=0$, tags $(1,2,3)$, $m=g=1$ and $P=0$, the tree values are $(1/2,1/6,1/12)$, $d=1/96$, and the nearest null is $(47,17,7)/96$, the samples of $(5/8)/t-13/96$. At $\delta=1/192$ the midpoint ambiguity is exact.

The support convention is consequential. If the null is changed to measures on $(0,\infty)$, $\mathcal L$ is strictly negative on every null. The same infimum distance follows by moving the nearest zero atom to a positive mass location tending to zero, but is no longer attained. In that modified contract equality $d=2\delta$ can be distinguished by the non-strict certificate $\mathcal L(y_{\rm obs})-\delta\|\mathcal L\|_1\ge0$; for the original class such equality cannot be distinguished. No positive uniform tolerance follows over unrestricted gains and masses.

\section{Sharp count, including deterministic adaptation}
\begin{theorem}
The noiseless tag threshold $k+3$ is sharp even among deterministic adaptive protocols making at most a prescribed number of queries.
\end{theorem}
\begin{proof}
Sufficiency was proved above. For $N\le k+1$ distinct tags, any positive atom can be chosen and the residual against the tree interpolated by a polynomial of degree at most $N-1\le k$. For $N=k+2=r+1$, only one signed order-$r$ difference $A$ remains. It is positive for the tree and is matched by a massless atom of weight $A/u(0)>0$. The residual interpolation polynomial over these $r+1$ nodes has zero leading coefficient because its order-$r$ divided difference is zero, so it has degree at most $k$. This gives a legal exact alias at every insufficient menu.

For a deterministic adaptive protocol, run it on a tree record and fix its realized transcript. Construct the positive null alias on the distinct queried tags by the preceding argument. Induction on query number shows the identical initial response forces identical subsequent query, response and stopping decision. Repetition adds no constraint. Thus no deterministic protocol with at most $k+2$ queries can guarantee exact discrimination. This reasoning does not prove a randomized-design lower bound.
\end{proof}

\section{High-tag certificate without a prior spectral scale}
We now retain the null and replace the tree alternative by a finite signed measure $\nu$ on $[0,\infty)$ with
\[
 \nu([0,\infty))=0,\qquad
 \int x\,d|\nu|(x)<\infty,\qquad
 c=-\int x\,d\nu(x)\ne0 .
\]
For $F_\nu(t)=\int(t+x)^{-1}\,d\nu(x)$, the zero-mass identity yields
\[
 t^2F_\nu(t)=-\int\frac{tx}{t+x}\,d\nu(x)\longrightarrow c .
\]
Dominated convergence uses $tx/(t+x)\le x$ and no second moment.

\begin{theorem}
For each fixed $\nu$ satisfying the conditions above and each $g>0$, there is a sound rational-query, absolute-precision protocol that terminates in finite time on that alternative under every permitted adversarial error sequence. The stopping scale need not be uniform over alternatives.
\end{theorem}
\begin{proof}
Fix distinct positive rational scales $s_0<\cdots<s_{r+1}$ and at positive integer stage $T$ query $t_i=Ts_i$ at absolute error $\delta_T=T^{-3}$. Define $U(v)=\prod_{i=0}^r(s_i+v)^{-1}$. Directly from the signed divided difference and zero total mass,
\[
 T^{r+2}A_T=g\int T\{U(x/T)-U(0)\}\,d\nu(x).
\]
The integrand converges to $xU'(0)$, and $|U'(v)|\le U(0)\sum_{i=0}^r s_i^{-1}$ for $v\ge0$. Therefore
\[
 T^{r+2}A_T\to gcU(0)\sum_{i=0}^r s_i^{-1}.
\]
For the weighted full-menu row of \eqref{direct}, without assuming positivity,
\[
 T^{r+2}\mathcal L_T(y)
 =-g\int\frac{x\,d\nu(x)}{\prod_{i=0}^{r+1}(s_i+x/T)}
 \longrightarrow gc\prod_{i=0}^{r+1}s_i^{-1}.
\]
Both limits use the finite absolute first moment. Thus if $c<0$ the shorter row is eventually strictly negative; if $c>0$ the full weighted row is eventually strictly positive.

The two row norms scale as $T^{-r}$, by the explicit DD coefficients (multiplication by $t_i$ contributes one factor $T$ for the full row). Their uncertainties are $O(T^{-r-3})$ whereas the nonzero signals are of order $T^{-r-2}$. At each stage reject only when
\[
 A_T^{\rm obs}+\delta_T\|a_T\|_1<0
 \quad\text{or}\quad
 \mathcal L_T^{\rm obs}-\delta_T\|\mathcal L_T\|_1>0 .
\]
Each inequality is impossible for a true positive null under allowed error, by \eqref{cone} and \eqref{direct}, and at least one eventually holds for every corruption of the fixed alternative. This proves finite alternative-side termination.
\end{proof}

No uniform stopping bound follows, even with $c=1$ and first absolute moment one. The measures $\nu_X=X^{-1}(\delta_0-\delta_X)$ satisfy these conditions, but their responses tend to zero at every fixed positive tag as $X\to\infty$. Against arbitrarily small positive massless spectra the data can therefore be arbitrarily close over any fixed finite set of stages at positive precision. The protocol does not guarantee a finite-time declaration of null membership.

\section{Checks and precise scope}
The accompanying exact rational checks test irregular distinct menus and multiple polynomial degrees, the exact cone, attained distance and midpoint aliases. The distinct full-menu check also evaluates rational bounds on an infinite-support signed example $\nu=\tfrac13\delta_0-\sum_{j\ge1}4^{-j}\delta_{2^j}$ with finite first but infinite second absolute moment. For $c=1$, the omitted tail of the full witness after $N$ terms is at most $2^{-N}/\prod_i t_i$, by positivity and the product denominator. Reversing the signed measure tests the negative shorter-row witness. These diagnostics supplement the general proofs.

The bare quadratic-gravity two-pole expression and the unusual spectral and continuation issues that motivate it are discussed in \cite{quadratic,ghost,fakeon}. The present result characterizes and rejects a specified positive scalar Stieltjes null under finite calibration-ambiguous observations. It does not establish full gravitational unitarity failure, physical fakeon identification, Lorentzian acausality, or interacting spectral reconstruction. Its exact threshold pertains to the stated gain, contact and admissible support contract.

\paragraph{AI assistance.} ChatGPT assisted mathematical derivation, proof checking and drafting. Exact Python checks supplement the analytic arguments. The named author is responsible for the results.


\begin{thebibliography}{9}
\bibitem{quadratic} J. F. Donoghue and G. Menezes, On Quadratic Gravity, \href{https://arxiv.org/abs/2112.01974}{arXiv:2112.01974}.
\bibitem{ghost} J. F. Donoghue and G. Menezes, Unitarity, stability and loops of unstable ghosts, Phys. Rev. D \textbf{100}, 105006 (2019), \href{https://arxiv.org/abs/1908.02416}{arXiv:1908.02416}.
\bibitem{fakeon} D. Anselmi, Fakeons, Microcausality and the Classical Limit of Quantum Gravity, Class. Quantum Grav. \textbf{36}, 065010 (2019), \href{https://arxiv.org/abs/1809.05037}{arXiv:1809.05037}.
\end{thebibliography}
\end{document}